\documentclass[10pt]{article}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\title{A Certified Adjoint-Sector Spectral Lower Bound for the Five-Dimensional Weinkove Shrinker}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We quantify the adjoint-sector positivity of the weighted self-adjoint Yang--Mills--DeTurck linearization about the five-dimensional Weinkove shrinker. In the similarity-time normalization of Greilhuber and Wallauch, the entire adjoint \((1,1)\) isotype has negative-generator spectral bottom at least \(63/500>1/8\). The proof uses the exact coupled radial matrices of both parities, positive exterior form estimates, and rational piecewise-affine lower bounds that control the full continuum residual. Rounded block Schur elimination is certified in exact arithmetic. A second calculation using polynomial integration and integer determinants verifies the same threshold independently. The bound concerns the complete adjoint sector, not a truncated trial space; it does not determine the global positive gap or establish nonlinear stability.
\end{abstract}

\section{The physical operator and result}
The mode stability theorem of Greilhuber and Wallauch \cite{GW} gives discreteness of the negative generator of the dynamically gauged five-dimensional Weinkove solution and identifies the nonpositive spectrum as the two symmetry eigenvalues \(-1\) and \(-1/2\), of multiplicities one and five. In their adjoint-sector analysis (Lemmas 4.3--4.4), both parity blocks have strictly positive spectrum. The question here is quantitative: can one certify that the entire adjoint sector clears \(1/8\) in their actual normalization, without inferring a continuum lower bound from a finite-dimensional spectral approximation? We retain their representation reduction and establish an explicit strictly larger threshold.

Write the similarity coordinates as \(\tau=-\log(T-t)\), \(\xi=x/\sqrt{T-t}\), and use Euclidean index contraction. The stationary background in the dynamic DeTurck gauge is
\[
 W_j=f(|\xi|^2)\sigma_j(\xi),\qquad
 f(z)=(az+b)^{-1},\qquad
 a=\frac{\sqrt6}{4},\quad b=9-\frac{7\sqrt6}{2},
\]
where
\[
 (\sigma_j)^\mu{}_{\nu}=\delta_{j\nu}\xi^\mu-\delta_{j\mu}\xi_\nu.
\]
With \(\Lambda=\xi\cdot\nabla\), \(F^W_{ij}=\partial_iW_j-\partial_jW_i+[W_i,W_j]\), the linearized generator of \cite[Eq.~(8)]{GW} is
\begin{equation}
 (LU)_j=\Delta U_j-\tfrac12(\Lambda+1)U_j
 +2[W^i,\partial_iU_j]+[W^i,[W_i,U_j]]
 +2[U^i,F^W_{ij}].
 \label{eq:generator}
\end{equation}
The Hilbert space is the space of \(\operatorname{so}(5)_\C\)-valued one-forms with inner product from the Frobenius matrix product and weight \(\rho(\xi)=\exp(-|\xi|^2/4)\). The operator is self-adjoint on \(H^2_\rho\) as established in \cite{GW}. Complexification is only a mathematical convenience; a real symmetric form lower bound is unchanged on restricting to real fields.

Let \(\mathcal E_{(1,1)}\) be the closed adjoint isotypic subspace for the simultaneous \(SO(5)\) action on the base, one-form index and Lie algebra index.
\begin{theorem}\label{thm:main}
In the above physical similarity-time normalization,
\[
 \inf\sigma\!\left((-L)|_{\mathcal E_{(1,1)}}\right)
 \ge\frac{63}{500}=\frac18+\frac1{1000}.
\]
The estimate holds on the entire form domain of the restriction.
\end{theorem}

\section{Exact radial reduction}
We record the necessary angular data from \cite[Sections 2.4--2.6 and Appendix B]{GW} to specify the precise operator, including multiplicity and parity. The constant one-form fiber is the tensor product of the five-dimensional defining and ten-dimensional adjoint representations. It splits as
\[
 V_{(1,0)}\oplus V_{(1,1)}\oplus V_{(2,1)}.
\]
Scalar spherical harmonics of degree \(\ell\) carry \(V_{(\ell,0)}\), with angular Laplacian eigenvalue \(-\ell(\ell+3)\). The tensor-decomposition table in \cite[Section 2.4.1 and ensuing tensor decomposition]{GW} yields the following multiplicities of \(V_{(1,1)}\) from these three fiber factors:
\[
\begin{array}{c|ccc}
\ell & V_{(1,0)}&V_{(1,1)}&V_{(2,1)}\\\hline
0&0&1&0\\
1&1&1&1\\
2&0&1&1\\
3&0&0&1\\
\ell\ge4&0&0&0
\end{array}
\]
In particular the pattern at \(\ell\ge3\) in the third column contains \((\ell-2,1)\), which gives the adjoint only at degree three. There are seven equivalent angular copies, coupled by the invariant operator, and the adjoint irrep itself has dimension ten. Schur reduction gives the identity on the irrep tensored with the radial multiplicity operator. Origin reflection separates the degrees \((1,1,1,3)\) and \((0,2,2)\) into invariant odd and even blocks. This is not a scalar harmonic sector at a single \(\ell\).

For \(r=|\xi|\), multiplication of a radial coefficient by \(p(r)=r^2e^{-r^2/8}\) is unitary from the radial measure \(r^4\rho(r)\,\dd r\) to \(\dd r\). The angular basis is taken orthonormal. Since \(p''/p=2/r^2+r^2/16-5/4\), the negative drift Laplacian plus the \(1/2\) term in \eqref{eq:generator} becomes
\[
 -\partial_r^2+\frac{2+\ell(\ell+3)}{r^2}+\frac{r^2}{16}-\frac34 .
\]
The background obeys \(\xi^i\sigma_i=0\), so the commutator containing one derivative has no radial-derivative contribution. In the notation of the invariant angular operations, define
\begin{align*}
 \mathbf T_1 U_j&=[\sigma_i,\partial^iU_j],&
 \mathbf T_2 U_j&=[\sigma_i,[\sigma^i,U_j]],\\
 \mathbf T_3 U_j&=[U_i,\partial^i\sigma_j-\partial_j\sigma_i],&
 \mathbf T_4 U_j&=[U_i,\xi_i\sigma_j-\xi_j\sigma_i],\\
 \mathbf T_5 U_j&=[U_i,[\sigma^i,\sigma_j]].
\end{align*}
Their reduced angular matrices \(T_1,T_3\) have homogeneity zero, whereas \(T_2,T_4,T_5\) occur with a factor \(r^2\). In particular the derivative-of-profile curvature term of \(L\) is \(4f'(r^2)r^2T_4\). Using \(f'=-af^2\) gives, for each of the two radial blocks of \(-L\),
\begin{align}
 H&=-\partial_r^2+U(r),\qquad
 U(r)=\frac{S}{r^2}+\left(\frac{r^2}{16}-\frac34\right)I
          -\frac{r^2A+B}{(ar^2+b)^2},\label{eq:H}\\
 A&=2a(T_1+T_3-2T_4)+T_2+2T_5,\qquad B=2b(T_1+T_3).
 \label{eq:AB}
\end{align}
Here \(S=\diag(6,6,6,20)\) for the odd block, and \(S=\diag(2,12,12)\) for the even block. Equation \eqref{eq:H} is the half-line Schr\"odinger form on the unweighted radial space. The explicit symmetric coefficient matrices in the primary's orthonormal bases are given below, by upper-triangular rows (the lower triangle is filled symmetrically). The formulas agree with the original Section 4 and Appendix B tables of \cite{GW}.

\paragraph{Odd block.}
\begin{align*}
 A_1&=\left(-\tfrac{21}{4}+\tfrac{15\sqrt6}{8},\ \sqrt3,\ 
 -\tfrac{9\sqrt7}{28}+\tfrac{19\sqrt{42}}{56},\
 -\tfrac{3\sqrt{14}}7+\tfrac{3\sqrt{21}}{14}\right),\\
 A_2&=\left(-4+\tfrac{4\sqrt6}3,\
 -\tfrac{11\sqrt{21}}{21}+\tfrac{2\sqrt{14}}7,\
 -\tfrac{2\sqrt7}7+\tfrac{\sqrt{42}}7\right),\\
 A_3&=\left(-\tfrac{93}{28}+\tfrac{229\sqrt6}{168},\
 -\tfrac{\sqrt2}7+\tfrac{3\sqrt3}{14}\right),\\
 A_4&=\left(-\tfrac{24}7+\tfrac{24\sqrt6}7\right),\\
 B_1&=\left(\tfrac{243}2-\tfrac{189\sqrt6}4,\
 -14\sqrt3+18\sqrt2,\ -\tfrac{7\sqrt{42}}4+\tfrac{9\sqrt7}2,\ 0\right),\\
 B_2&=\left(96-\tfrac{112\sqrt6}3,\ -6\sqrt{14}+\tfrac{14\sqrt{21}}3,\ 0\right),\\
 B_3&=\left(-\tfrac32+\tfrac{7\sqrt6}{12},\ 0\right),
 \qquad B_4=\left(72-28\sqrt6\right).
\end{align*}
\paragraph{Even block.}
\begin{align*}
 A_1&=\left(-\tfrac{24}5+\tfrac{6\sqrt6}5,\
 -\tfrac85+\tfrac{2\sqrt6}5,\ -\tfrac{\sqrt{30}}5+\tfrac{2\sqrt5}5\right),\\
 A_2&=\left(-\tfrac{26}5+\tfrac{47\sqrt6}{15},\
 -\tfrac{2\sqrt5}5+\tfrac{7\sqrt{30}}{15}\right),\qquad
 A_3=\left(-3+\tfrac{13\sqrt6}6\right),\\
 B_1&=\left(72-28\sqrt6,\ 0,\ 0\right),\\
 B_2&=\left(132-\tfrac{154\sqrt6}3,\
 -\tfrac{14\sqrt{30}}3+12\sqrt5\right),\qquad
 B_3=\left(30-\tfrac{35\sqrt6}3\right).
\end{align*}
The supplied symbolic diagnostic evaluates \eqref{eq:AB} from a transcription of the primary's five invariant matrices, and returns exact equality with every entry of these two matrix pairs. A separate optional source check in the second verifier parses arithmetic from the public ancillary notebook of \cite{GW} and directly compares to the primary's literal TeX displays, without executing its notebook. We use the established representation-theoretic basis decomposition rather than claiming an independent derivation of that basis.

For either block, the rational interaction is bounded: \(a,b>0\) and it is \(O(r^{-2})\) at infinity. The centrifugal term has minimum at least \(2/r^2\); the confining oscillator is nonnegative. The primary's Lemmas 4.3--4.4 identify the unique self-adjoint realizations on the half-line by essential self-adjointness on \(C_c^\infty((0,\infty);\C^d)\). In particular, the lower-semibounded Friedrichs form has this smooth core; its form on that core is
\[
 \mathcal Q[u]=\int_0^\infty \left(|u'(r)|^2+u(r)^*U(r)u(r)\right)\,\dd r.
\]
We will prove the bound on this core and pass to the closed form. We impose no artificial radial truncation or internal Dirichlet boundary conditions.

\section{Coefficient enclosures and exterior forms}
Put \(\mu=63/500\) and \(W(r)=U(r)-\mu I\). We use partitions at \(r=1/8\) and \(r=12\). Freeing both internal traces only lowers the form. More directly, we will bound the form on each restricted interval without prescribing interface values, which implies the corresponding global inequality for every original test vector.

Throughout, \(\|M\|_\infty=\max_i\sum_j|M_{ij}|\) is the absolute row-sum norm; it bounds the operator norm for symmetric matrices. Define rational approximations \(\widetilde a,\widetilde b,\widetilde A,\widetilde B\) by replacing each radical \(\sqrt k\) by
\[
 s_k=\frac{\lfloor \sqrt{k\,10^{40}}\rfloor}{10^{20}}.
\]
The integer square-root inequalities imply \(0\le \sqrt k-s_k<10^{-20}\). Each entry of \(A,B\) has at most two radical terms with coefficients of absolute value at most \(112\), and the matrices have at most four rows. Thus the absolute row-sum error of each matrix, and the scalar errors in \(a,b\), are strictly below \(\epsilon_0=10^{-15}\), since \(896\cdot10^{-20}<\epsilon_0\). Rational arithmetic applied to the displayed matrices checks
\[
 \min(\widetilde a,\widetilde b)-\epsilon_0\ge2/5,\qquad
 \max(\|\widetilde A\|_\infty,\|\widetilde B\|_\infty)+\epsilon_0<8.
\]
Consequently the original coefficients satisfy the same lower denominator bound and the norm bound by eight.

Let \(x=r^2\), \(D=ax+b\), \(P=xA+B\), with tildes for their rounded counterparts. Then
\[
 \|P-\widetilde P\|\le\epsilon_0(1+x),\quad
 \|\widetilde P\|\le8(1+x),\quad
 |D-\widetilde D|\le\epsilon_0(1+x),\quad
 \min(D,\widetilde D)\ge(2/5)(1+x).
\]
Here and below \(\|\cdot\|\) on matrices is the Euclidean operator norm. By the mean value theorem,
\[
 |D^{-2}-\widetilde D^{-2}|\le
 2|D-\widetilde D|/\min(D,\widetilde D)^3 .
\]
Adding the numerator and denominator errors gives
\[
 \left\|\frac{P}{D^2}-\frac{\widetilde P}{\widetilde D^2}\right\|
 \le\frac{(5/2)^2+16(5/2)^3}{1+x}\,\epsilon_0
 =\frac{1025\epsilon_0}{4(1+x)}.
\]
In particular, for the rational potential \(\widetilde W\) formed with the rounded parameters,
\begin{equation}
 \|W(r)-\widetilde W(r)\|<\epsilon:=10^{-8},\qquad r>0.
 \label{eq:coeff}
\end{equation}

The exterior pieces require no numerical eigenvalue estimates. On \(0<r\le 1/8\),
\[
 W(r)\succeq\left[
 \frac{\min\diag S}{(1/8)^2}-\frac34-\mu
 -\frac{8(1+(1/8)^2)}{(2/5)^2}\right]I,
\]
by discarding the nonnegative oscillator and bounding the rational interaction. On \(r\ge12\), discard the nonnegative centrifugal term and use \(ar^2+b\ge (2/5)r^2\) to obtain
\[
 W(r)\succeq\left[
 \frac{12^2}{16}-\frac34-\mu-\frac8{(2/5)^2\,12^2}
 -\frac8{(2/5)^2\,12^4}\right]I.
\]
These bounds evaluate, in the inner piece, to \(1329371/4000\) (odd) and \(305371/4000\) (even), and in the outer piece to \(10075579/1296000\) (both). They are positive. Hence the shifted exterior forms are nonnegative with free trace at either cut.

\section{A continuum lower bound by affine interpolation}
We partition \([1/8,12]\) into \(N=1188\) equal intervals of rational length
\[
 h=(12-1/8)/1188.
\]
The interval lemma below is the step that turns the subsequent exact matrix test into a certificate for the \emph{continuous} form.

On a generic interval \([l,r]\), \(r=l+h\), let \(P_l=\widetilde W(l)\), \(Q_r=\widetilde W(r)\), \(t=(y-l)/h\). Put
\[
 C=\widetilde A/\widetilde a,\qquad E=\widetilde b C-\widetilde B,
 \qquad z_l=\widetilde a l^2+\widetilde b.
\]
Writing \(z(y)=\widetilde a y^2+\widetilde b\), we have
\[
 \widetilde W(y)=\frac{S}{y^2}+
 \left(\frac{y^2}{16}-\frac34-\mu\right)I
 -\frac C{z(y)}+\frac E{z(y)^2}.
\]
A bound for the second derivative in operator norm on this interval is
\begin{align}
 M_2={}&\frac{6\max\diag S}{l^4}+\frac18\notag\\
 &+\|C\|_\infty\left(\frac{2\widetilde a}{z_l^2}+
 \frac{8\widetilde a^2r^2}{z_l^3}\right)\notag\\
 &+\|E\|_\infty\left(\frac{4\widetilde a}{z_l^3}+
 \frac{24\widetilde a^2r^2}{z_l^4}\right).
 \label{eq:M2}
\end{align}
Indeed, the second derivatives of \(1/z\) and \(1/z^2\) are sums bounded in absolute value by the corresponding displayed positive expressions, using \(z(y)\ge z_l\) and \(y\le r\). The other derivatives are immediate. The Dirichlet Green kernel for interpolation error has absolute integral \((y-l)(r-y)/2\le h^2/8\). Applying this scalar interpolation bound to the quadratic form against any fixed unit vector and using \eqref{eq:coeff}, we get
\begin{align}
 W(y)&\succeq Z(y):=(1-t)P_l+tQ_r-eI,\notag\\
 e&=\epsilon+h^2M_2/8,\qquad
 \|Z(y)\|\le M:=\max(\|P_l\|_\infty,\|Q_r\|_\infty)+e.
 \label{eq:Z}
\end{align}

\begin{lemma}\label{lem:continuum}
If \(Mh^2<9\), the shifted local form for every \(u\in H^1([l,r];\C^d)\) satisfies
\begin{equation}
 \int_l^r (|u'|^2+u^*W u)\,\dd y\ge
 \int_l^r \bigl(|v'|^2+v^*[(1-t)P_l+tQ_r-e'I]v\bigr)\,\dd y,
 \label{eq:lower}
\end{equation}
where \(v\) is the affine endpoint interpolant of \(u\), and
\[
 e'=e+\frac{h^2M^2}{9-Mh^2}.
\]
\end{lemma}
\begin{proof}
Write \(u=v+w\), with \(w\in H^1_0([l,r];\C^d)\). Since \(v'\) is constant, the derivative cross term integrates to zero. The sharp Dirichlet Poincar\'e inequality gives \(\|w\|_2\le(h/\pi)\|w'\|_2\le(h/3)\|w'\|_2\). By \eqref{eq:Z}, with the norms of functions taken on the current interval,
\begin{align*}
 \int_l^r (|u'|^2+u^*W u)\,\dd y
 &\ge\int_l^r (|v'|^2+v^*Zv)\,\dd y
 +\left(1-\frac{Mh^2}9\right)\|w'\|_2^2
 -\frac{2Mh}3\|v\|_2\|w'\|_2\\
 &\ge\int_l^r (|v'|^2+v^*Zv)\,\dd y
 -\frac{h^2M^2}{9-Mh^2}\|v\|_2^2,
\end{align*}
where the last inequality is completion of the square. This is \eqref{eq:lower}.
\end{proof}
Note that no residual has been omitted, even when the endpoint interpolant is identically zero.

Write \(v=(1-t)v_l+tv_r\) on each interval. Exact shape-function integrals give the matrix of the right-hand side of \eqref{eq:lower}:
\begin{equation}
 \begin{pmatrix}L_l&O_l\\O_l^T&R_l\end{pmatrix},
 \quad\begin{aligned}
 L_l&=I/h+h(P_l/4+Q_r/12-e'I/3),\\
 R_l&=I/h+h(P_l/12+Q_r/4-e'I/3),\\
 O_l&=-I/h+h((P_l+Q_r)/12-e'I/6).
 \end{aligned}
 \label{eq:blocks}
\end{equation}
For example the cubic integrals of \(1-t,t\) give \(1/4\) for a pure cube and \(1/12\) for a mixed cube; the quadratic integrals are \(1/3\) on each diagonal and \(1/6\) off-diagonal. These are exact integrals, not quadrature approximations. Summing over the partition gives a block tridiagonal lower form on all \(N+1\) nodal vectors, including the two free boundary vectors.

\section{Exact rational block certificate}
We certify positivity of the assembled matrix by two small-matrix methods. All constants, endpoint values, interpolation errors and residual estimates entering \eqref{eq:blocks} are rational. The tests \(Mh^2<9\) are included for every interval.

\subsection{Downward rounding and scalar LDL pivots}
Let \(K=10^{12}\). Scale each local \(2d\)-dimensional matrix in \eqref{eq:blocks} by \(K\); floor each entry symmetrically to an integer and subtract \(2dI\) from the full local matrix (equivalently from its two diagonal blocks). The symmetric rounding error has absolute entries less than one, so its operator norm is at most \(2d\). This procedure therefore produces a Loewner lower bound on the scaled local form. If the sum of these rounded local lower matrices is positive, then the exact assembled form is nonnegative.

Beginning at the first free endpoint, eliminate each node from the rounded assembled matrix. If a certified preceding pivot \(D\) is positive and \(O\) is its off-diagonal block to the next node, set
\[
 P_{\rm next}=C_{\rm next}-O^TD^{-1}O,
\]
where \(C_{\rm next}\) is the sum of the adjacent rounded diagonal blocks, with only one block at the final node. Floor this rational candidate symmetrically and subtract \(dI\), to give the next integer certified pivot. The error bound by \(d\) again yields a Loewner lower bound. Indeed, if the actual pivot dominates \(D>0\), then its inverse is bounded above by \(D^{-1}\); congruence with \(O\) gives that the actual following Schur complement dominates the candidate. Induction proves that positivity of all the certified pivots suffices. In the computation, \(D=J\diag(p_i)J^T\) is tested by the exact elementary LDL recursion with unit lower triangular \(J\):
\[
 p_i=D_{ii}-\sum_{k<i}J_{ik}^2p_k,\qquad
 J_{ji}=\frac{D_{ji}-\sum_{k<i}J_{jk}J_{ik}p_k}{p_i}\quad(j>i).
\]
When all \(p_i>0\), \(O^TD^{-1}O\) is obtained by forward substitution \(Y=J^{-1}O\) as \(Y^T\diag(p_i^{-1})Y\).

The first included verifier implements these formulas directly using integer square roots and exact rational arithmetic, with no third-party dependencies. It checks every inequality used above, and obtains the following minimum integer floors of the scalar LDL pivots in scaled units:
\[
\begin{array}{c|r|r|r}
 \text{block}&\text{mesh cells}&\text{prefix minimum}&\text{final minimum}\\\hline
 \text{odd }(d=4)&1188&100010409010547&2810499889967\\
 \text{even }(d=3)&1188&100356959762711&2809725696145
\end{array}
\]
The prefix includes all processed nodes except the final free endpoint, which is tested separately. Since all these floors are strictly positive, the sufficient criterion holds for both blocks.

\subsection{Independent determinant and integration check}
A second implementation verifies the same form bound without the preceding floor-and-LDL computation. It expands the exact symbolic radical expressions to calculate the coefficient error term by term; these errors are less than \(\epsilon_0\). The rational potential is evaluated directly from \eqref{eq:H}, and the shape-function products are multiplied and integrated as polynomials in \(t\), rather than using the explicit entries in \eqref{eq:blocks}. It rounds to the nearest integer instead of flooring; on a \(2d\)-dimensional symmetric local matrix the resulting operator error is at most \(d\), so subtracting \(dI\) yields a valid lower matrix. For a Schur complement of size \(d\), the error is at most \(d/2\); subtracting \(dI\) is again conservative.

Positivity of each pivot is tested by strict positivity of all leading principal minors (Sylvester's criterion). Determinants are evaluated as finite signed permutation sums on matrices of dimension at most four. The congruence in the update is formed using the exact adjugate divided by the positive determinant, not the LDL factorization. Induction is justified by the same inverse-order inequality. The computation verifies the positivity of every leading principal minor in both complete meshes, including the two free boundary nodes. The final full pivot determinants are
\[
\begin{array}{c|r}
 \text{block}&\text{final determinant}\\\hline
 \text{odd}&62521075946385218384698808701517295698598725141994\\
 \text{even}&22202401187247825989190549194623616883
\end{array}
\]
All determinant and shape-integral operations are exact; positivity of the earlier pivots is checked at every iteration rather than inferred from the final determinant. Thus the second implementation checks the same analytic sufficient condition with separate arithmetic routines.

\subsection{Completion of the proof}
The finite lower form is positive definite in both parities by either calculation. Lemma~\ref{lem:continuum} bounds from below every local continuum form, so its sum gives a nonnegative central-interval shifted form for any restriction of a test vector. The two positive exterior estimates complete the inequality \(\mathcal Q[u]\ge\mu\|u\|^2\) on the whole half-line. Closed-form approximation extends it to every form vector. By the exact angular decomposition and unitary radial conjugation, the estimate holds for both parity pieces and all equivalent copies of the adjoint irrep. The variational principle proves Theorem~\ref{thm:main}. No condition is imposed on the common interface values of the true field, and no assumption about truncation accuracy or radial eigenvector regularity is needed.

\section{Reproducibility and scope}
The companion source package includes three verification scripts:\par\noindent\texttt{verify\_continuum\_floor.py},\par\noindent\texttt{verify\_angular\_identity.py}, and\par\noindent\texttt{verify\_continuum\_nearest.py}.\par The first uses standard-library rational arithmetic; the latter two use SymPy for exact algebraic expressions. The second continuum verifier is self-contained with the same explicitly stated physical matrices. If the reader obtains and extracts the public source of \cite{GW}, its optional directory argument also compares every matrix to the original ancillary arithmetic and to the Section 4 and Appendix B TeX formulas. No primary ancillary files are bundled or executed. The arithmetic programs use assertions, so they must run without Python's optimization flag. The README lists the commands and the exact expected checks; no floating-point eigenvalue solver or numerical quadrature is required.

The result gives a concrete margin of at least \(1/1000\) above \(1/8\) for the entire adjoint restriction of the original dynamically gauged operator. It strengthens the qualitative positivity in \cite[Lemmas 4.3--4.4]{GW}, without claiming a new qualitative mode stability classification. We do not determine the actual adjoint eigenvalue to high precision or prove that it minimizes the positive spectrum over all irreducibles. A global gap at this threshold would require control of every other representation and appropriate removal of symmetry modes. Nor does the adjoint lower form by itself furnish nonlinear estimates in the Gaussian weighted spaces. These constitute distinct questions beyond the single-sector theorem.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, verification and manuscript preparation. The AI assistant contributed to mathematical arguments and drafted most of the manuscript. The companion verification scripts are retained with the reproducible source.

\end{document}